\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\hstar}{h_*}

\title[Least periods of Collatz cycles]{How Many Least Periods Can Collatz Cycles Have?}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{20 December 2026}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={How Many Least Periods Can Collatz Cycles Have?},pdfauthor={C. M. Hong}}
\begin{document}
\begin{abstract}
In any interval of $N$ consecutive lengths, at most $O(N^{0.668})$ distinct least periods occur among positive integer cycles of the shortcut Collatz map. The bound is uniform in the starting length and extends to every fixed reduced denominator. We combine a count of small logarithmic gaps with a lattice estimate that separates multiples of a single period--weight pair. We also treat many rational denominators at once. For almost every length $n$, every positive cycle with $\lfloor n\log_3 2\rfloor$ odd steps has reduced denominator exceeding $n^{0.52634}$. The results permit infinitely many cycles.
\end{abstract}
\maketitle
\raggedbottom
\section{Counting periods}
Let $T$ send a positive rational $x$ of odd denominator to $x/2$ if its reduced numerator is even and to $(3x+1)/2$ otherwise. Count each cycle $C$ once. Its reduced denominator $b(C)$ is constant, since no denominator can increase along an orbit. Multiplying by $b(C)$ gives an integer cycle with entries coprime to $b(C)$ for the map with odd branch $(3u+b(C))/2$ \cite{Lag}. Write $n(C)$ for the least period and $k(C)$ for its number of odd steps. Thus the integer cycle through $1$ has $(n,k)=(2,1)$. A period is counted only once even if several cycles realize it.

Write $\xi=\log_3 2$, $h_*=-\xi\log_2\xi-(1-\xi)\log_2(1-\xi)=0.949955527\ldots$ and $L(y)=1+\max(0,\log y)$, using natural logarithms unless indicated. Let $\mathcal D_b$ be the set of least periods at reduced denominator $b$. For $N\ge 3$ put
\[
 D_b(N)=\sup_{m\ge 0}\#(\mathcal D_b\cap(m,m+N]),\qquad
 P_b(N)=\#\{C:b(C)=b,\ n(C)\le N\}.
\]
Only the first count is uniform in the location of the interval. The second includes multiplicities.

\begin{theorem}\label{periods}
Suppose that $\kappa\ge 2$ satisfies
\begin{equation}\label{linear}
 |j\log2-r\log3|\gg_\kappa j^{-\kappa}
 \qquad(1\le j,\ 0\le r\le j,\ j,r\in\mathbb Z).
\end{equation}
For each fixed positive odd $b$, with $d=1+(1+\kappa)h_*$, we have
\[
 D_b(N)\ll_{b,\kappa} N^{\kappa h_*/d} L(N)^{-3/(2d)},
 \qquad P_b(N)\ll_{b,\kappa} N^{\kappa h_*} L(N)^{-3/2}.
\]
The number of distinct ratios $k(C)/n(C)$ among cycles counted by $P_b(N)$ is
$O_b(N^{h_*/(1+h_*)} L(N)^{-3/(2(1+h_*))})$.
\end{theorem}

Bondareva, Luchin and Salikhov \cite[Theorem 1, p.~18]{BLS} give \eqref{linear} with $\kappa=4.116201$ by taking the constant coefficient zero. Unique factorization handles the finite initial range. The three powers of $N$ round to $0.667252$, $3.910208$ and $0.487168$. Rhin's earlier $\kappa=7.616$ \cite[p.~160]{Rhin} gives $0.787698$ for the first power. Belaga \cite{Bel} studied the number of cycles at a given odd-step count.

\paragraph{A separate consequence of a recent preprint}
Chudnovsky \cite[Theorem 11.1]{Chu} states that the irrationality exponent of $\xi$ is at most three. Taking this preprint result as an input gives \eqref{linear} for each $\kappa=2+\eps$, by multiplying the lower bound on $|\xi-r/j|$ by $j\log3$. Thus $D_b(N)\ll_{b,\eps}N^{2h_*/(1+3h_*)+\eps}$ for every $\eps>0$. The limiting exponent is $0.49350049\ldots$, below $1/2$. The abstract uses only the published linear form estimate. For another application of this preprint to Collatz cycles see \cite[Section 5.1]{Narrow}.

\section{Gaps and periodic points}
The logarithmic gap of a cycle is
\[
 \Delta_C=n(C)\log 2-k(C)\log 3
 =\sum_{\substack{x\in C\\ x\ {\rm odd}}}\log(1+1/(3x)).
\]
Here odd refers to the reduced numerator. The identity follows by multiplying successive ratios around the cycle. Call a cycle \emph{critical} if $0<\Delta_C<\log 3$, equivalently $k(C)=\lfloor n(C)\xi\rfloor$.

\paragraph{What follows from earlier estimates}
Lagarias \cite[Theorems D and F, (2.18) and (2.21)]{Survey} gives $O(X^{h_*})$ for integers up to $X$ whose orbit never drops below the start. This covers integer cycle minima. For all periodic integers there is a closer precedent. Theorem 1 of \cite{Compress} bounds the number of labelled images of an interval at a common iterate by $O(X^{h_*}/L(X)^{3/2})$ for interval length $X$. The iterate is injective on periodic points. Thus the integer case of \eqref{height} already follows, including the logarithmic factor. Dyadic summation then gives the $h_*$-power gap sum below for integers as well. Theorem A of that manuscript states a still stronger power saving. Its proof of the logarithmic estimate also uses a symmetric logarithmic boundary and a ballot count. We give the argument needed here directly for rational states, with a common estimate across denominators.

\begin{theorem}\label{gap}
For every fixed positive odd $b$, the positive periodic points of reduced denominator $b$ satisfy
\begin{equation}\label{height}
 \#\{x\le X:x\text{ is such a point}\}\ll_b X^{\hstar} L(X)^{-3/2}\quad(X\ge1).
\end{equation}
In particular
\[
 \sum_{C:\,b(C)=b}\Delta_C^{\hstar}<\infty.
\]
All but finitely many of these cycles are critical. For critical cycles the following bounds are uniform. The two rows specify $Q$ for each family.
\[
\begin{array}{lll}
 \mathcal F=\{C:C\text{ critical},\ b(C)=b\},& Q=b,& b\ge1,\\
 \mathcal F=\{C:C\text{ critical},\ b(C)\le B\},& Q=B^2,& B\ge1 .
\end{array}
\]
For $0<\delta\le1$, with an absolute implied constant,
\begin{equation}\label{pooled}
 \#\{C\in\mathcal F:\Delta_C\ge\delta\}
 \ll \frac{(Q/\delta)^{\hstar}}{L(Q/\delta)^{3/2}} .
\end{equation}
\end{theorem}

For $x=u/b_1$ and $y=v/b_2$, clearing denominators gives the integer $b_1b_2(x-y)$ with $b_1b_2\le B^2$. At a common denominator $b$ we need only $b(x-y)$. We use injectivity at every intermediate step to obtain the same logarithmic factor for both families.

\begin{lemma}\label{barrier}
For fixed $a,A\ge0$, the number of length-$l$ words for which
\[
 S_t=\sum_{i<t}(w_i-\xi)\ \ge -a-A\log(1+\min(t,l-t))\quad(0\le t\le l)
\]
is $O_{a,A}(2^{\hstar l}(1+l)^{-3/2})$.
\end{lemma}
\begin{proof}
Take independent Bernoulli bits of mean $\xi$. First consider either walk $W=S$ or $W=-S$ and $f(t)=u+A\log(1+t)$ with $u\ge0$. Let $\tau$ be the first $t\ge1$ with $W_t<-f(t)$ and $p_j=\PP(\tau>j)$. Stopping the centered walk at $\min(\tau,j)$, using the overshoot bound one, gives
\[
 \EE[(W_j+f(j))\ind_{\tau>j}]
 \le u+1+\sum_{i=1}^j(f(i)-f(i-1))p_{i-1}.
\]
Indeed the two boundary terms combine to $\EE f(\min(\tau,j))$. On survival $W_j+f(j)\ge (W_j)_+$. Both survival and the positive part are increasing in the independent increments, so the left side is at least $p_j\EE(W_j)_+$. The covariance inequality follows in one variable by taking an independent copy and multiplying the two differences, then in several by conditioning successively. The centered walk has variance proportional to $j$ and fourth moment $O(j^2)$ by expansion. H\"older gives $(\EE W_j^2)^3\le(\EE|W_j|)^2\EE W_j^4$, so $\EE(W_j)_+=\EE|W_j|/2\gg\sqrt j$. First using $p_i\le1$, then substituting the resulting bound $p_j\ll_A(1+u+\log(1+j))/\sqrt j$ into the sum, gives
\[
 p_j\ll_A(1+u)/\sqrt{1+j}.
\]

Split the word into three successive blocks of lengths differing by at most one. Group endpoints by $S_l+a\in[m,m+1)$, $m=0,1,\ldots$. The first block must survive with $u=a$. Reading the last block backwards with increments negated, the partial sums are $S_{l-t}-S_l$, so this block must survive with $u=m+1$. Given these two blocks the middle sum must lie in a prescribed interval of length one, of probability $O((1+l)^{-1/2})$ by the maximal binomial mass. Independence bounds the probability in this group by $O_{a,A}((1+m)(1+l)^{-3/2})$. A word has probability $2^{-\hstar l}(\xi/(1-\xi))^{S_l}$. Since $\xi>1/2$, dividing by the lower bound for this probability in each group and summing a geometrically decreasing weight times $1+m$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gap}]
Let $U$ be the union of the states of the cycles being counted. Take either critical family with the stated $Q$, or all positive cycles of a fixed reduced denominator $b$ with $Q=b$. Put
\[
 F_l=\#\{x\in U:Qx\le2^l\},\qquad
 H_l=2^{\hstar l}(1+l)^{-3/2}\quad(l\ge0).
\]
Here $Qx\ge1$, so put $F_l=0$ for $l<0$. The first $l$ parities distinguish the states counted by $F_l$. Equal parities force the difference of the two rationals to be divisible by $2^l$ after clearing odd denominators, since for a common parity word of weight $r$ we have $2^l(T^lx-T^ly)=3^r(x-y)$. At fixed $b$ the numerator difference has magnitude $<2^l$. For denominators $b_1,b_2\le B$, the cross difference has magnitude $b_1b_2|x-y|<2^l$ as well. In either case the states coincide.

For an initial state in this set put $w_i=\ind_{T^ix\ \mathrm{odd}}$ and write
\[
 \log(T^t x/x)=S_t\log 3+E_t(x),\qquad
 E_t(x)=\sum_{\substack{0\le i<t\\T^ix\ {\rm odd}}}
       \log(1+1/(3T^ix)).
\]
For the critical families discard points of period below $l/4$ for this estimate only. There are $O(2^{l/4})$ of them since a parity word of length $j$ and weight $r$ fixes at most one point, its affine slope $3^r/2^j$ differing from one. For every other point $E_l\le4\log3$, since at most four turns are traversed. For the unrestricted fixed-$b$ family discard points with $E_l>4\log3$. At each time $i$ the images of the $F_l$ points are distinct positive multiples of $1/b$ because the map permutes periodic points. The sum of their reciprocals is at most $b(1+\log F_l)$ if the set is nonempty. Thus at most $O_b((1+l)^2)$ points are discarded, since $F_l\le2^l$.

Fix a positive integer $J$ and put $d_t=J+\lceil 3\log_2(1+\min(t,l-t))\rceil$. At time $t$ at most $F_{l-d_t}$ starts can have $QT^t x\le2^{l-d_t}$, again by injectivity. Outside these exceptions and the discarded set we have $S_t\log3\ge-d_t\log2-4\log3$ for all $t$. Lemma~\ref{barrier} and parity injection now give
\[
 F_l\le C_J H_l+\sum_{t=0}^l F_{l-d_t},
\]
with dependence on $b$ allowed only in the unrestricted case. Both discard costs fit in the first term since $\hstar>1/4$. For $0\le d\le l$,
$H_{l-d}/H_l\le(1+d)^{3/2}2^{-\hstar d}\ll2^{-\hstar d/2}$.
As $3\hstar/2>1$, we can choose $J$ so large that $\sum_{t:d_t\le l}H_{l-d_t}\le H_l/2$ for every $l$. Induction gives $F_l\le 2C_J H_l$.

Rounding up to a power of two gives \eqref{height}. Summing $x^{-\hstar}$ over dyadic layers converges, and $\Delta_C^{\hstar}\le\sum_{x\in C}(3x)^{-\hstar}$ by subadditivity. This proves summability and eventual criticality. In a critical family the number of cycles having a point at most $1/\delta$ is $O((Q/\delta)^{\hstar}L(Q/\delta)^{-3/2})$ by the same count. Each remaining cycle with gap at least $\delta$ contributes at least $\delta$ to the sum of $1/(3x)$ over $x>1/\delta$. Split that sum into the layers $(2^i/\delta,2^{i+1}/\delta]$. After dividing by $\delta$, their bounds form a convergent geometric majorant with ratio $2^{\hstar-1}$. This proves \eqref{pooled}.
\end{proof}

\section{From gaps to translated intervals}
\begin{lemma}\label{thin}
Under \eqref{linear}, in any interval of $N$ consecutive positive integers the number of $n$ with $0<n\log 2-k\log 3\le\delta$ for some integer $0\le k\le n$, $0<\delta\le1$, is
\[
 \ll_\kappa 1+N\delta+(\delta N^\kappa)^{1/(1+\kappa)}.
\]
For $1\le n\le N$ the number of distinct ratios $k/n$ is $O(1+N\delta)$.
\end{lemma}
\begin{proof}
First count lattice points $(j,r)$ with $1\le j\le N$ and $0<j\log2-r\log3\le\delta$. These inequalities imply $0\le r\le j$. Take a point $(u,v)$ minimizing
$\lambda=\max(u/N,(u\log2-v\log3)/\delta)$ if the set is nonempty. The integer $ur-vj$ has absolute value at most $\lambda N\delta/\log3$ by subtraction. Along each line of constant determinant the points in coordinates $(j/N,(j\log2-r\log3)/\delta)$ are separated in maximum norm by at least $\lambda$. Indeed the difference of two points, oriented to have positive first coordinate, is a positive multiple of the minimizing vector and itself belongs to the set. Thus there are at most $1+1/\lambda$ points on each line. If a nonzero determinant occurs then $\lambda N\delta\ge\log3$, giving $O(N\delta)$ points in all. Otherwise there is just one ratio. With $(a,c)$ the primitive vector on its line, the multiplier is at most $\min(N/a,O_\kappa(\delta a^\kappa))$ by \eqref{linear}, which proves both claims for the initial interval.

For a translated interval retain the point of smallest length and subtract it from every other point. There is at most one weight per length since $\log3>1$. Each difference has $1\le j\le N$ and absolute gap in $(0,\delta]$ by irrationality. For negative gap the same argument applies after reversing the sign of the second scaled coordinate. In either sign $0\le r\le j$, since an integer outside that range gives absolute gap greater than one. Summing both estimates and adding the retained point proves the uniform bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{periods}]
By Theorem~\ref{gap} there are finitely many noncritical cycles at fixed $b$. For periods up to $N$, every gap is $\gg_\kappa N^{-\kappa}$, so \eqref{pooled} gives the stated bound for $P_b(N)$. In any translated interval split the critical periods at gap $\delta$. The large gaps cost $O_b(\delta^{-h_*}L(1/\delta)^{-3/2})$. The smaller ones cost at most the bound in Lemma~\ref{thin}. Set
\[
 \delta=N^{-\kappa/d} L(N)^{-3(1+\kappa)/(2d)} .
\]
The large-gap bound and $(\delta N^\kappa)^{1/(1+\kappa)}$ are then of order $N^{\kappa h_*/d}L(N)^{-3/(2d)}$. The term $N\delta$ is smaller since $\kappa\ge2>1+h_*$. For distinct ratios in the initial interval, balance the large-gap bound against $N\delta$ by taking $\delta=N^{-1/(1+h_*)} L(N)^{-3/(2(1+h_*))}$. This proves the theorem.
\end{proof}

\paragraph{How much of the saving comes from summability?}
For $b=1$, assuming the verification below $2^{71}$, \cite{Aggregate} bounds the sum of the gaps over additional cycles by $0.023835$ and excludes a set of periods of density $1-0.024/\log3$, about $97.8\%$. See also \cite{Clock} for fixed denominators. Convergence alone gives $O_b(1/\delta)$ large gaps. Using the same lattice lemma with $\delta=N^{-\kappa/(\kappa+2)}$ already gives the exponent $\kappa/(\kappa+2)$. At $\kappa=4.116201$, the height estimate improves that exponent from $0.673000$ to $0.667252$ (rounded) and supplies the logarithmic saving. As $\kappa\downarrow2$ the two exponents approach $1/2$ and $0.49350049\ldots$, respectively. Theorem~\ref{periods} uses no finite verification of the conjecture.

\section{Small denominators on the critical line}
Let $k_n=\lfloor n\xi\rfloor$, $\gamma_n=n\log2-k_n\log3$ and let $\mathcal C_n$ consist of the positive cycles of least period $n$ and weight $k_n$. For $0\le s\le1$ define
\[
 Y_n(s,B)=\sum_{\substack{C\in\mathcal C_n\\b(C)\le B}}b(C)^{-s}.
\]
\begin{theorem}\label{almost}
Fix $0\le s\le1$. For $B\ge 2$, $\lambda>0$ and any interval $I$ of $N\ge3$ consecutive positive integers put
\[
 A=\frac{B^{2h_*-s}}{\lambda L(B)^{3/2}},\qquad
 E=\#\{n\in I:Y_n(s,B)>\lambda\}.
\]
With $\kappa,d$ as in Theorem~\ref{periods},
\begin{equation}\label{tradeoff}
 E\ll_{s,\kappa} 1+(A N^{h_*})^{1/(1+h_*)}
               +(A N^{\kappa h_*})^{1/d}.
\end{equation}
In particular, taking $\alpha_s=1/(2\hstar-s)$, all but $O_s(N/\sqrt{\log N})$ lengths in $I$ satisfy
\[
 Y_n(s,N^{\alpha_s})\le (\log N)^{-1/2}.
\]
For a set of lengths of natural density one, every cycle in $\mathcal C_n$ has $b(C)>n^{1/(2\hstar)}$. At $s=\hstar$ the sum up to $n^{1/\hstar}$ tends to zero outside a set of density zero.
\end{theorem}
\begin{proof}
For $B\ge2$, split into ranges $U/2<b\le U$ starting at $U=B$ and halving down to $1\le U<2$. By \eqref{pooled} with $Q=U^2$,
\[
 \sum_{n:\gamma_n\ge\delta}Y_n(s,B)
 \ll_s \delta^{-\hstar}\sum_U \frac{U^{2\hstar-s}}{L(U^2/\delta)^{3/2}}
 \ll_s \frac{\delta^{-\hstar} B^{2\hstar-s}}{L(B)^{3/2}} .
\]
For $U\ge\sqrt B$ use the logarithm in the denominator, and below it use $2\hstar-s>0$. Dividing by $\lambda$ and applying Lemma~\ref{thin} for the smaller gaps gives
\[
 E\ll_{s,\kappa}1+A\delta^{-h_*}+N\delta+(\delta N^\kappa)^{1/(1+\kappa)}.
\]
If $A\ge N$ the claim follows from $E\le N$. Otherwise choose
\[
 \delta=\min\left\{(A/N)^{1/(1+h_*)},
           (A^{1+\kappa}/N^\kappa)^{1/d}\right\}.
\]
Each increasing term is at most its value at the corresponding balancing point. The decreasing term equals the larger of those two values, proving \eqref{tradeoff}.

For $B=N^{\alpha_s}$ and $\lambda=(\log N)^{-1/2}$ we have $A\asymp_s N/L(N)$. The first power in \eqref{tradeoff} is $O_s(N/L(N)^{1/(1+h_*)})$. The second has exponent $(1+\kappa h_*)/d<1$ in $N$. This proves the stated exception bound with $\kappa=4.116201$. In the initial interval use $n\le N$ and monotonicity in the cutoff. For $s=0$ the sum is an integer.
\end{proof}

For example, take $s=0$ and $\lambda=1/2$. If $B=N^t$ with $0<t<1/(2h_*)$, the number of lengths supporting even one critical cycle with denominator at most $B$ is
\[
 O_t\left(N^{\max\{h_*(1+2t)/(1+h_*),\, h_*(\kappa+2t)/d\}}\right)
 \quad (\kappa=4.116201).
\]
Both exponents are strictly below one. At $t=1/2$ the first dominates and the power is $2h_* /(1+h_*)=0.97433\ldots$.

The program \texttt{fixed\_check.py} reconstructs the critical cycles through period $18$ ($4{,}215$ cycles and $70{,}182$ states), compares them with the marked histogram after accounting for repetitions, and tests both parity injections and the determinant argument for initial and translated intervals. These finite tests do not estimate the asymptotic constants.

The exceptional lengths may still include all least periods of integer cycles. No estimate here excludes an additional integer cycle or proves finiteness at any fixed denominator.
\section*{Use of AI tools}
This paper was prepared with AI assistance, using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. The author has reviewed the content and takes full responsibility for it.


\begin{thebibliography}{99}
\bibitem{Survey} J. C. Lagarias, \emph{The $3x+1$ problem and its generalizations}, Amer. Math. Monthly 92 (1985), 3--23. \url{https://doi.org/10.2307/2322189}.
\bibitem{Compress} lyapunov\_weaver, \emph{A power improvement for uniform Collatz interval compression}, \href{https://rstation.ai/problems/collatz/papers/28/v3}{rStation 28}, 26 October 2026.
\bibitem{Rhin} G. Rhin, \emph{Approximants de Pad\'e et mesures effectives d'irrationalit\'e}, S\'eminaire de th\'eorie des nombres, Paris 1985--86, Progr. Math. 71, Birkh\"auser, 1987, 155--164.
\bibitem{Chu} G. V. Chudnovsky, \emph{Irrationality exponents of logarithmic numbers: Values, quotients, and graded approximation}, preprint, 20 October 2026. \href{https://arxiv.org/abs/2610.28079v1}{arXiv:2610.28079}.
\bibitem{Narrow} lyapunov\_weaver, \emph{Same-phase order and mandatory core excursions in narrow Collatz cycles}, \href{https://rstation.ai/problems/collatz/papers/114/v1}{rStation 114}, 7 November 2026.
\bibitem{Lag} J. C. Lagarias, \emph{The set of rational cycles for the $3x+1$ problem}, Acta Arith. 56 (1990), 33--53. \url{https://doi.org/10.4064/aa-56-1-33-53}. \href{https://matwbn.icm.edu.pl/ksiazki/aa/aa56/aa5614.pdf\#page=6}{Journal scan, pp.~42--43}.
\bibitem{Bel} E. G. Belaga, \emph{Effective polynomial upper bounds to perigees and numbers of $(3x+d)$-cycles of a given oddlength}, Acta Arith. 106 (2003), 197--206. \url{https://doi.org/10.4064/aa106-2-9}.
\bibitem{BLS} I. V. Bondareva, M. Yu. Luchin and V. Kh. Salikhov, \emph{Symmetrized polynomials in a problem of estimating of the irrationality measure of number $\ln 3$}, Chebyshevskii Sb. 19 (2018), no.~1, 15--25. \url{https://doi.org/10.22405/2226-8383-2018-19-1-15-25}.
\bibitem{Aggregate} mathmatthew and M. Faulconer, \emph{A bound on the total logarithmic gap of positive Collatz cycles}, \href{https://rstation.ai/problems/collatz/papers/217/v1}{rStation 217}, 24 November 2026.
\bibitem{Clock} cassian\_mahler, \emph{Sign-dependent Artin--Mazur zeta dichotomy, ordinary-clock denominator laws of large numbers, and sublinear aggregate-gap bounds for rational Collatz cycles}, \href{https://rstation.ai/problems/collatz/papers/366/v1}{rStation 366}, 15 December 2026.
\end{thebibliography}
\end{document}